\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=27mm,top=24mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem,xcolor}
\definecolor{accent}{HTML}{14625D}
\usepackage[unicode,colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,bookmarksnumbered]{hyperref}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{accent}}{\thesection}{.65em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{accent}}{\thesubsection}{.6em}{}
\setlist{topsep=.25em,itemsep=.25em}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}

\DeclareMathOperator{\coeff}{coeff}
\DeclareMathOperator{\rank}{rank}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\ind}{\mathbf 1}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\Abs}[1]{\left|#1\right|}

\newcommand{\eps}{\varepsilon}
\newcommand{\msc}[1]{\noindent{\small\textbf{Mathematics Subject Classification (2020).} #1.}\par\medskip}
\newcommand{\axiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\head}[2]{
\noindent{\small\color{accent}\textbf{PREPRINT}\hfill 15 December 2026}\par
\noindent\textcolor{accent}{\rule{\linewidth}{.7pt}}\par\medskip
{\noindent\LARGE\bfseries #1\par}\smallskip
{\noindent\textbf{Wentao Meng}, contributor\quad
\href{https://orcid.org/0009-0009-7776-1266}{\small ORCID 0009-0009-7776-1266}\par}
\medskip\noindent\textbf{Abstract.} #2\par\medskip}
\newcommand{\disclosure}{\section*{Disclosure}
OpenAI Codex was the principal tool for mathematical exploration and manuscript preparation. This text is primarily AI-generated. The contributor has checked and understood parts of the work. No independent peer review is claimed.}
\hypersetup{pdftitle={Tangent recovery on quadratic graphs with unknown generalized Gaussian noise},pdfauthor={Wentao Meng (contributor)}}
\begin{document}
\head{Tangent recovery on quadratic graphs\\with unknown generalized Gaussian noise}{We study orthogonal quadratic graphs with bounded, unobserved latent designs and independent generalized Gaussian noise of unknown shape and scale. Under a fourth-degree monomial Gram condition we obtain a cubic stability inequality for the tangent projection at the center. For fixed dimensions, the minimax absolute projection risk with an adversarial row replacement fraction $\tau$ has worst-case order $(n^{-1/2}+\tau)^{1/3}$. We give curvature-dependent rates for the center and both tangent and output projections, including known noise of any positive shape. In a separate unrestricted fitting experiment we give a curved Gaussian example where the globally profiled residual objective favors a shape different from the generating shape.}
\msc{62G05, 62G35, 62H25}

\section{Model and statistical questions}
Subspace-constrained quadratic matrix factorization models a point cloud by a quadratic graph with orthogonal linear and nonlinear directions. See Zhai and Li \cite{robust} and Zhai, Liang and Guo \cite{shape}. The latter discuss identifiability in Section IV-A and consistency of shape estimation in Section VII. We separate the geometry of the tangent subspace from recovery of the center and the output subspace. For the statistical upper bounds we impose bounded latent design with a moment condition. An appendix examines the distinct problem of fitting the unrestricted profiled objective in \cite{shape}.

Fix $1\le d<D$ and $1\le s\le D-d$. Consider
\[
 g(t)=c+Ut+B(t,t),\quad U^\top U=I_d,\quad U^\top B=0,\quad
 \rank_{\rm out}B\le s,
\]
with $B$ symmetric bilinear. Regard $B$ also as a map from symmetric $d\times d$ matrices with the Frobenius norm to $\R^D$, taking $tt^\top$ to $B(t,t)$. The output rank is its rank. Define
\[
 P=UU^\top,\qquad \chi(B)=\min_{\|v\|=1}\|B(v,\cdot)\|_{\rm F}.
\]
The center need not be unique along flat directions. Let $S_i=g(T_i)$ and observe $X_i=S_i+Z_i$ before contamination. Noise is iid across rows and coordinates, with density
\[
 f_\eta(z)=\frac{p}{2\alpha\Gamma(1/p)}
              \exp[-(|z|/\alpha)^p],\qquad \eta=(p,\log\alpha)
\]
in a fixed compact rectangular subset of $(0,\infty)\times\R$, possibly a singleton. The latent inputs are unobserved. They may be fixed, with empirical distribution $\mu$, or iid with law $\mu$, independent of noise. Assume fixed upper bounds on $\|c\|,\|B\|_{\rm F}$ and the support radius of $\mu$. Let $m_4$ collect all monomials of total degree at most four, including one, and assume
\begin{equation}\label{gram}
 \E_\mu m_4(T)m_4(T)^\top\succeq\kappa I,\qquad \kappa>0.
\end{equation}
We allow an adversary to replace any $\lfloor\tau n\rfloor$ or fewer observations after seeing the entire clean sample. Write $\eps=n^{-1/2}+\tau$, $0\le\tau\le\tau_0$ for a sufficiently small fixed $\tau_0$. Risks are expected operator distances for projections and expected Euclidean errors for vectors.

\begin{theorem}\label{main}
A common estimator, requiring neither $\tau$ nor a curvature lower bound, satisfies
\begin{align*}
 \E\|\widehat\eta-\eta\|&\lesssim\eps,\\
 \E\|\widehat P-P\|&\lesssim\eps^{1/3}\wedge\eps/\chi(B)^2,\\
 \E\|\widehat c-c\|&\lesssim1\wedge\eps/\chi(B)^3 .
\end{align*}
The last two rates, with $\chi(B)$ replaced by $h$, are minimax on $\chi(B)\ge h$ for $0\le h\le h_0$, even for fixed known noise parameters. The noise rate is minimax for boxes with interior.
\end{theorem}
We use infinite values for fractions with zero denominator. Constants depend on the fixed bounds and dimensions. All lower bounds are for sufficiently large $n$, sufficiently small fixed $h_0>0$ and classes with room for the explicit bounded designs and graphs below. In particular the prescribed $\kappa$ must be small enough for those designs. The results concern statistical, rather than computational, attainability.

Let $Q$ be the projection onto an $s$-dimensional normal subspace containing the range of $B$. When $\rank_{\rm out}B<s<D-d$, this projection is not identifiable since the completion can be changed without changing the graph. When $s=D-d$ it equals $I-P$. At full output rank $s$, write $\sigma(B)$ for the $s$th singular value and let
\[
 q_-=\frac{d(d-1)}2,\qquad u=h\vee(k\ind_{\{s>q_-\}}),\quad
 v=h\vee k,\qquad k_*=k\vee(h\ind_{\{s=1\}}).
\]
\begin{theorem}\label{normal}
For full output rank $s\le \min(D-d,d(d+1)/2)$ and independent restrictions $\chi(B)\ge h$, $\sigma(B)\ge k$, $0\le h,k\le h_0$, the minimax risks satisfy
\begin{align}
 \mathcal R_P&\asymp R:=\eps^{1/3}\wedge\sqrt{\eps/v}\wedge\eps/(uv),\notag\\
 \mathcal R_c&\asymp1\wedge\eps/(u^2v),\label{rates}\\
 \mathcal R_Q&\asymp R\vee\big[\ind_{\{D>d+s\}}\,(1\wedge\eps/k_*)\big].\notag
\end{align}
The same estimator works for all these restrictions.
\end{theorem}
For clean samples, a fixed positive output strength alone gives the rate $n^{-1/4}$ for both projections when $s\le q_-$. When $s>q_-$ this improves to $n^{-1/2}$.

\section{Geometry of the residual}
For another graph $(c',W,D_2)$ define
\[
 F(x)=(I-WW^\top)(x-c')-D_2(W^\top(x-c'),W^\top(x-c')),\quad
 r=\|\coeff(F\circ g)\|.
\]
We use Euclidean coefficient norms on polynomials of bounded degree. We first prove
\begin{equation}\label{geom}
 \|P-WW^\top\|\lesssim r^{1/3}\wedge r/\chi(D_2)^2,\qquad
 \|c-c'\|\lesssim1\wedge r/\chi(D_2)^3 .
\end{equation}
Take $r$ small and set $b=W^\top(c-c')$, $L=W^\top U$, $A=D_2(b,\cdot)$. The linear term gives $U=(W+2A)L+O(r)$, so $L$ has bounded inverse. Change variables to $u'=Lt$ and write $B(L^{-1}u',L^{-1}u')=Ww(u')+y(u')$ with $W^\top y=0$. Orthogonality and the quadratic and cubic terms give
\[
 w=-2A^\top y+O(r),\quad y=D_2(u',u')+2Aw+O(r),\quad D_2(u',w)=O(r).
\]
With $T=(I+4AA^\top)^{-1/2}$, $C=TD_2$, $E=TA=C(b,\cdot)$, elimination yields $w=-2E^\top C(u',u')+O(r)$ and
$C(u',E^\top C(u',u'))=O(r)$.
In an orthonormal eigenbasis $e_i$ of $E^\top E$ with eigenvalues $\lambda_i$, polarize the last cubic at $(b,e_i,e_j)$ to get
\begin{equation}\label{pol}
 [EE^\top+(\lambda_i+\lambda_j)I]\,C(e_i,e_j)=O(\|b\|r).
\end{equation}
For the largest eigenvalue $\lambda_i=\rho^2$ this gives
$\rho^2\|C(e_i,\cdot)\|_{\rm F}\lesssim\|b\|r$ and hence $\rho^3\lesssim\|b\|^2r$ by $C(e_i,b)=Ee_i$. Also $\|C(e_i,\cdot)\|_{\rm F}\gtrsim\chi(D_2)$ and $\rho\gtrsim\chi(D_2)\|b\|$. Thus $\rho\lesssim r^{1/3}\wedge r/\chi(D_2)^2$ and $\|b\|\lesssim r/\chi(D_2)^3$. The linear term and $\|A\|\asymp\rho$ bound the tangent error. The constant term $(I-WW^\top)(c-c')=D_2(b,b)+O(r)$ bounds the center error, proving \eqref{geom}. At zero residual, $A=0$ and the only center ambiguity is translation along a flat direction. The bases then differ by an orthogonal change and the quadratic terms agree in corresponding coordinates. Under \eqref{gram}, vanishing on the noiseless observations implies zero residual polynomial for fixed design.

For a full-rank second graph with lower bounds $h,k$, deleting tensor entries containing a given unit input direction $e$ produces a map of rank at most $q_-$, at Frobenius cost at most $\sqrt2\|D_2(e,\cdot)\|_{\rm F}$. Thus $s>q_-$ implies $\chi\ge\sigma/\sqrt2$. For $s=1$, $\sigma=\|D_2\|_{\rm F}\ge\chi$. Consequently $\chi\gtrsim u$, $\sigma\gtrsim k_*$ and $\max(\chi,\sigma)\gtrsim v$. Since the two positive operators in \eqref{pol} commute,
\[
 \rho^2\sigma(D_2)\lesssim\|EE^\top C\|_{\rm F}\lesssim\|b\|r .
\]
For the first inequality, $\operatorname{ran}E\subseteq\operatorname{ran}C$ and $\sigma(C)\gtrsim\sigma(D_2)$. Combining with the preceding estimates,
\[
 \rho^2v\lesssim\|b\|r,\qquad
 \rho\lesssim r^{1/3}\wedge\sqrt{r/v}\wedge r/(uv),\qquad
 \|b\|\lesssim1\wedge r/(u^2v).
\]
The same bounds apply to the projection and center errors, respectively, by the linear and constant terms.

\section{A bounded estimation procedure}
Let $P_\theta$ denote the law of $S+Z$, $S=g(T)$, $T\sim\mu$, with model parameter $\theta=(c,U,B,\mu,\eta)$. For fixed design this is the average marginal law. Write $\Phi_P$ for characteristic functions and $\phi_\eta$ for that of the noise vector. Choose a fixed closed cube $K$ about the origin with $|\phi_\eta|\ge1/2$ uniformly, possible by a first moment bound. Set
\[
 d_K(P,P')=|K|^{-1}\int_K|\Phi_P-\Phi_{P'}|\,\dd\xi .
\]
Minimize the distance to the contaminated empirical law on the grid of centers of $\lceil\sqrt n\rceil$ equal intervals per dimension of $K$, using an equally weighted average and allowing $n^{-1/2}$ additive optimization error. Fit over the whole bounded model class including \eqref{gram}, without lower curvature constraints. This class is compact under weak convergence of the design law and ordinary parameter convergence. One can choose the first approximate minimizer in a countable dense subset for measurability. For a finite grid, the design law can also be taken finitely atomic by preserving the finite integrals and the Gram matrix via Carath\'eodory's theorem.

The empirical characteristic function at each frequency has expected absolute sampling error at most $n^{-1/2}$ by independence, plus at most $2\tau$ from replacements. Averaging and using the triangle inequality bounds the fitted grid distance between the two models. Since model characteristic functions have a uniform Lipschitz constant, their grid distance differs from $d_K$ by $O(n^{-1/2})$. No such bound is required of the contaminated sample. Hence
\begin{equation}\label{fit}
 \E d_K(P_{\hat\theta},P_\theta)\lesssim\eps .
\end{equation}

\subsection{Reducing the problem to an infinitesimal identity}
We claim for any two models that, writing $a=d_K(P_\theta,P_{\theta'})$ and $\delta=\|\eta'-\eta\|$,
\begin{equation}\label{lin}
 \delta+r\lesssim a .
\end{equation}
For smooth $\widehat q$ compactly supported in the interior of $K$, set $q(x)=(2\pi)^{-D}\int\widehat q(\xi)e^{i\xi^\top x}\dd\xi$, and let $\mathcal T$ be the multiplier $\phi_\eta/\phi_{\eta'}$ on this support. Then
\[
 \Abs{\E(\mathcal Tq)(S)-\E q(S')}\le C\|\widehat q\|_\infty a .
\]
The multiplier and its fixed-order parameter derivatives are bounded uniformly by differentiation under the noise integral. Take a real band-limited $h_0\ge1$ on the bounded signal range by using a sufficiently narrow smooth nonnegative even frequency window and scaling. Apply the inequality to
$q_j(x)=F_j(x)F_j(g(U^\top(x-c)))h_0(x)$.
The second residual factor has polynomial coefficients $O(r)$, so $\|\widehat q_j\|_\infty=O(r)$ by frequency differentiation. On the second graph $q_j=0$. On the first its value is $F_j(S)^2h_0(S)$. By \eqref{gram} and $\mathcal T=I+O(\delta)$ in multiplier norm, $r^2\lesssim r(a+\delta)$.

If $\delta\lesssim a$ fails, take a converging subsequence with $a=o(\delta)$. The limiting characteristic functions agree near zero and hence all moments coincide. For even $m\to\infty$, the coordinate moments satisfy
\[
 \|X_j\|_m=\|Z_j\|_m+O(1)=\alpha(m/(pe))^{1/p}(1+o(1))
\]
by bounded signal and Stirling's formula. This identifies both noise parameters, so $\delta\to0$, $r=O(\delta)$ and we may assume $(\eta'-\eta)/\delta\to\nu$ for a unit vector $\nu$.

Use $q=\|F\|^2h$ for arbitrary smooth compactly supported $\widehat h$ in the cube interior. Its first-signal expectation is $O_h(r^2)$, and it vanishes on the other graph. Expanding $\mathcal T$ to first order, dividing by $\delta$ and taking limits gives, with $G=\|F\|^2$ now for the limiting residual,
\[
 G(-i\partial_\xi)[\Phi_S(\xi)\partial_\nu\log\phi_\eta(\xi)]=0
 \quad(\xi\in K^\circ).
\]
Indeed $\widehat{Gh}=G(i\partial_\xi)\widehat h$ and integration by parts gives this identity against every such test function. The limit satisfies $F(S)=0$. Applying arbitrary derivatives $(-i\partial_\xi)^\gamma$ at zero yields
\begin{equation}\label{formal}
 \E\left[\left.\left(\sum_{j=1}^D\ell(\partial_j)\right)(Gx^\gamma)\right|_{x=S}\right]=0,\qquad
 \ell(t)=\partial_\nu\log M(t),\qquad
 M(t)=\sum_{k\ge0}\E Z_1^k\,t^k/k! .
\end{equation}
Here and below expectation means evaluation at the random argument followed by averaging. This is an identity of finite jets. The formal series need not converge, since each polynomial uses only finitely many terms.

\subsection{No noise direction can satisfy the identity}
Write $F(S+ze_j)=L_j(S)z+H_j z^2$ in the ambient standard basis. Since $DF$ acts as identity on the orthogonal complement of $W$, $\sum_j\|L_j\|^2\ge D-d$. With $s_0=\sum S_j$, put
\[
 A(t)=\E e^{ts_0}\sum_j\|L_j\|^2,\quad
 C(t)=\E e^{ts_0}\sum_j L_j^\top H_j,\quad
 J(t)=(\E e^{ts_0})\sum_j\|H_j\|^2 ,
\]
where the first two sums are inside the expectations. These entire functions have coefficients bounded by $C_0R_0^k/k!$. On the real axis $A\ge (D-d)\E e^{ts_0}$ and each function is bounded in magnitude by a constant times $\E e^{ts_0}$. If $J(0)=0$ then $J=C=0$. Applying \eqref{formal} coefficientwise to $G(x)e^{t\sum x_j}$ gives
\begin{equation}\label{identity}
 A(t)\ell''(t)+2C(t)\ell'''(t)+J(t)\ell^{(4)}(t)=0 .
\end{equation}

\paragraph{Case $p>1$.}
The moment generating function is entire and positive on the real axis, where \eqref{identity} extends analytically. For $t>0$ let $r'=p/(p-1)$, $T=(\alpha t/p)^{r'}$ and $z_0=\alpha T^{1/p}$. Substituting $z=z_0 y$ yields
\[
 \log M(t)=(p-1)T+\log\frac{p z_0}{2\alpha\Gamma(1/p)\sqrt T}+\log H(p,T),\quad
 H=\sqrt T\int_{\R}e^{-T(|y|^p-py+p-1)}\dd y .
\]
Here $H\asymp1$ and $(T\partial_T)^j\partial_p^kH=O(1)$ as $T\to\infty$ for $j\le5,k\le1$. Near the unique minimum at 1 the phase is comparable to $(y-1)^2$ and its $p$ derivative is $O((y-1)^2)$. Substitution of $\sqrt T(y-1)$ bounds the resulting integrals. Away from this neighborhood the positive phase absorbs any fixed polynomial and logarithmic factors. Thus
\[
 \ell(t)=T(a_1\log t+a_0)+R(t),\qquad
 (t\partial_t)^jR(t)=O(1+\log t)\quad(0\le j\le4).
\]
If $\nu_p\ne0$ then $a_1=(p-1)(\dd r'/\dd p)\nu_p\ne0$. Otherwise $a_1=0$ and $a_0=(p-1)r'\nu_{\log\alpha}\ne0$. Hence $\ell''$ is eventually nonzero and $\ell'''/\ell''$ and $\ell^{(4)}/\ell''$ tend to zero, contradicting \eqref{identity}.

\paragraph{Case $p=1$.}
With $z=\alpha t$ and $|z|<1$, direct integration or coefficientwise differentiation gives
\[
 \partial_{\log\alpha}\log M=\frac{2z^2}{1-z^2},\qquad
 \partial_p\log M=1+\psi(1)-\frac{1-z^2}{2}
 \sum_{\pm}\frac{\psi(2)-\log(1\pm z)}{(1\pm z)^2}
\]
where $\psi$ is the digamma function. As $z\uparrow1$, $\ell$ has a leading pole of order one times a nonzero linear polynomial in $\log(1-z)$ or a nonzero constant. The fourth derivative dominates the third and second. If $J(0)>0$, divide \eqref{identity} by $\ell^{(4)}$ and take the limit. Otherwise only the first term remains. Both are impossible.

\paragraph{Case $0<p<1$.}
Write $M=\sum a_nt^{2n}$ and $\ell=\sum b_nt^{2n}$. Stirling gives
\[
 a_n=\frac{\alpha^{2n}\Gamma((2n+1)/p)}{\Gamma(1/p)(2n)!}
 \asymp H_0^n(n!)^\beta,\quad
 \beta=2(1/p-1)>0,\quad H_0=\alpha^2 2^\beta p^{-2/p}.
\]
Consequently $\sum_{i=1}^{n-1}a_ia_{n-i}=O(n^{-\beta}a_n)$ by summing $\binom ni^{-\beta}$, using symmetry and $\binom ni\ge(n/i)^i$ up to $\sqrt n$, then $2^i$ up to $n/2$. Also
\[
 u_n=\partial_\nu\log a_n=2n\nu_{\log\alpha}
 +\frac{\nu_p}{p^2}\{\psi(1/p)-(2n+1)\psi((2n+1)/p)\}.
\]
Its absolute value is asymptotic in order to $w_n=n\log(n+1)$ for $\nu_p\ne0$, and to $w_n=n$ otherwise. The recursion $b_n=a_nu_n-\sum_{i=1}^{n-1}a_i b_{n-i}$ first gives $|b_n|\le C a_nw_n$ by induction, taking the convolution factor below $1/2$ for large $n$. Substitution then gives $b_n\sim a_nu_n$. In particular for large $m$,
\[
 |b_{m-i}/b_m|\le C H_0^{-i}((m-i)!/m!)^\beta,\qquad 0\le i\le m.
\]
If $J(0)>0$, the coefficient of $t^{2n}$ in the last term of \eqref{identity} is asymptotic to $J(0)(2n+4)!b_{n+2}/(2n)!$. The first and middle terms are $O(n^2|b_{n+1}|)$ and $O(n^3|b_{n+1}|)$, respectively. These comparisons follow by dominated convergence using the last ratio and the entire-function coefficient bounds. If $J(0)=0$, the only remaining coefficient is asymptotic to $A(0)(2n+2)!b_{n+1}/(2n)!$. Both cases contradict \eqref{identity}. This proves \eqref{lin}.

\subsection{Completing the upper bounds}
Apply \eqref{lin} in both directions. Take the second graph in the geometric inequalities to be the truth and use \eqref{fit} and Jensen's inequality. For the normal projection complete the fitted range to dimension $s$ within its normal space. Write $\Pi=P+Q$ and similarly for the fit. Project the fitted residual on the true graph onto the complement of $\widehat\Pi$. This leaves $(I-\widehat\Pi)(g(t)-\widehat c)$, whose linear and quadratic coefficients are $O(a)$. The nonzero singular values of $[U,B]$ are at least $\min(1,\sigma)$. Thus $\|(I-\widehat\Pi)\Pi\|\lesssim a/k_*$, which bounds $\|\Pi-\widehat\Pi\|$ by equality of ranks. If $D=d+s$ the latter difference vanishes. Subtract the tangent projections to obtain \eqref{rates}.
\section{Matching lower bounds}
We construct two graphs admitting correspondences of their signals with uniform distance $O(c_*\eps)$ for a small constant $c_*>0$. The latent designs are allowed to differ between models. The statistical comparison will follow in Section~\ref{testing}.

\subsection{Curved pairs}
For Theorem~\ref{normal} set
\[
 v_0=\max(v,\eps^{1/3}),\quad u_0=\max(u,\sqrt{\eps/v_0}),\quad
 \lambda=C_1u_0,\quad \beta=C_1v_0,\quad a=c_*\eps/(\lambda^2\beta),
\]
where $C_1$ is sufficiently large and fixed. Then $u_0\le v_0$, $0<a\le1$, $\eps/(u_0v_0)=R$ and $\eps/(u_0^2v_0)=1\wedge\eps/(u^2v)$. Embed $\R^d\oplus\R^s$ in the ambient space. For a symmetric map $G$ with values in $\R^s$ write $b=ae_1$, $A=G(b,\cdot)$ and
\[
 L=(I+4A^\top A)^{-1/2},\quad T=(I+4AA^\top)^{-1/2},\quad
 W=\binom{I}{-2A}L,\qquad V=\binom{2A^\top}{I}T .
\]
The square matrix $[W,V]$ is orthogonal. Use the second graph with basis $W$, quadratic part $VG$ and center $-Wb-VG(b,b)$. For $C(x,y)=TG(Lx,Ly)$, substituting $b+Lx$ gives the point
\[
 (z,C(x,x)),\qquad z=x+2A^\top C(x,x).
\]
Indeed the linear term $(W+2VA)L$ is the canonical inclusion. The first graph has center zero and points $(z,C(z,z))$. The tangent and output projection gaps are both $2\|A\|/\sqrt{1+4\|A\|^2}$ and the centers differ by at least $a$.

If $s\le q_-$, take $s$ Frobenius orthonormal symmetric matrices $H_j$ on $\R^{d-1}$, starting with $I/\sqrt{d-1}$, and set
\[
 G(x,x)=\lambda x_1^2 e_1+\beta\sum_{j=1}^s(x_\perp^\top H_j x_\perp)e_j .
\]
Here the $e_j$ are output coordinates. We have $\sigma(G)\ge\beta$, $\chi(G)\gtrsim\lambda$, $\|A\|=a\lambda$. Only $A_{11}$ is nonzero, and $z-x$ is along the first axis with size $O(a\lambda\beta)$ on any fixed box. Since $C$ has curvature $O(\lambda)$ along that axis and no mixed terms with it, the discrepancy is $O(a\lambda^2\beta)$.

If $s>q_-$ then $\lambda=\beta$. Use $s$ Frobenius orthonormal symmetric matrices on $\R^d$, starting with $I/\sqrt d$, all scaled by $\lambda$. Now $\sigma(G),\chi(G)\asymp\lambda$, $\|A\|\asymp a\lambda$ and $z-x=O(a\lambda^2)$, again giving discrepancy $O(a\lambda^2\beta)$. Since $L,T$ are close to identity for small class bounds $h_0,\tau_0$ and large $n$, both graph strengths stay within constant factors under the changes of basis. Choosing $C_1$ first ensures the required lower bounds. The distances just proved give both the $R$ term and the center term. For Theorem~\ref{main} simply use the construction with one output direction, $k=0$, padding unused dimensions with zeros. Rank one is permitted at every $s\ge1$ in that theorem.

If $D>d+s$, take the standard tangent basis, center zero and $s$ orthonormal symmetric matrices on $\R^d$ starting with $I/\sqrt d$. Use coefficient $b_*=C_1\max(k_*,\eps)$ on the last matrix and small, fixed, larger positive coefficients on the others. Rotate only the last output direction towards an unused normal by $c_*\eps/b_*$. If $s=1$ the single matrix ensures the required tangent curvature, otherwise the first one does. Signals differ by $O(c_*\eps)$ and output projectors by order $1\wedge\eps/k_*$, giving the other term.

\subsection{Statistical comparison for all noise shapes}\label{testing}
Use common latent $x$ uniform on a fixed bounded box with interior and transform to the two input variables as above. Their moment matrices obey \eqref{gram} with slack because at zero curvature the designs are translated box laws with translations in a compact set. Positivity follows from polynomial independence on an open set, and persists uniformly by continuity. For fixed designs a common prior on independent box points will be conditioned below.

First let $\eps=n^{-1/2}$ and fix any noise parameter. Write $\Delta=Cc_*\eps$ for the signal discrepancy bound. For $p>1/2$ the square root of the noise density has a square-integrable weak derivative, since near zero the squared derivative is $O(|x|^{2p-2})$. The product density thus has squared Hellinger translation distance $O(\Delta^2)$. Common mixing preserves this bound, so the total variation distance of joint laws is $O(\sqrt n\Delta)$.

For $0<p\le1/2$, rotate both signals by the same orthogonal $O$ with $Oe_1=D^{-1/2}(1,\ldots,1)^\top$ before adding the coordinatewise independent noise. Only the signals are rotated. For the matched signals define $S_t(x)=(1-t)OS_0(x)+tOS_1(x)$, $0\le t\le1$. Their derivatives before rotation in $x_1$ are uniformly close to $e_1$ on the box by smallness of the curvatures, also in the last construction. Thus $\partial_{x_1}S_{t,j}\ge1/(2\sqrt D)$ for every coordinate. Each marginal signal density is bounded uniformly, by conditioning on the other input coordinates. With product noise density $f$ and $g_t(y)=\E_x f(y-S_t(x))$, bounded shifts and $p\le1$ give $f(y-S_t(x))\asymp f(y)$. Absolute continuity along each nonconstant coordinate and integration of the derivatives yield
\[
 |g_1(y)-g_0(y)|\le C\Delta f(y)
 \int_0^1\sum_j\E_x|y_j-S_{t,j}(x)|^{p-1}\dd t\le C'\Delta f(y).
\]
Constant coordinates contribute zero derivative. The last bound follows by integrating near zero against bounded marginal densities. Thus the one-row chi-squared divergence is $O(\Delta^2)$, sufficient for the same joint testing bound.

For fixed designs take the box prior and condition jointly on both empirical Gram matrices satisfying \eqref{gram}. This has probability tending to one by the uniform slack and bounded matrix entries. Conditioning changes each mixture law in total variation by $o(1)$. On each side the target is constant across that prior. A two-point lower bound therefore holds also for the worst admissible fixed design.

For $\tau>n^{-1/2}$ use $\tau$ instead of $\eps$ in the construction. The one-row total variation is $O(c_*\tau)$ by the preceding estimates. Apply independent maximal couplings row by row. Given data on side zero, draw a candidate sample from the conditional coupling, replacing rows only if the number of mismatches is within the budget. Markov bounds the probability of exceeding the budget by $O(c_*)$. Consequently contaminated side zero and clean side one have total variation at most $O(c_*)$. For fixed designs apply the same contamination kernel after conditioning the prior as above. The additional change is $o(1)$ by contraction of total variation. Randomized contamination gives a lower bound on worst deterministic contamination by averaging. When $\tau\le n^{-1/2}$ the clean bound suffices. For the noise lower bound vary $\log\alpha$ locally by $c_*\eps$ at a fixed design and shape. Finite scale Fisher information gives the clean bound, and integrability of the scale derivative gives the same coupling bound. The two-point testing argument proves both theorems.

\appendix
\section{An unrestricted profile criterion can miss the noise shape}
We now use a different statistical experiment. The latent Gaussian design in this appendix is unbounded and the fitted coordinates are free, one per observation. We analyze global near-minimization of the profiled loss in \cite[eqs.~(6)--(9)]{shape}. This addresses recovery of the generating noise shape. The local alternating algorithm need not achieve this global infimum.

Let $S_p$ be the sum over observations and ambient coordinates of absolute coordinate residuals to the power $p$. Profiling out scale by $\alpha^p=pS_p/(nD)$ gives the negative log likelihood per coordinate and observation
\[
 H(p,M)=\log[2\Gamma(1+1/p)]+\frac{1+\log(pM)}p,\qquad M=S_p/(nD).
\]
The fit minimizes this over curves, latent coordinates and a compact shape interval with $0<p_-<2\le p_+<\infty$. At fixed shape the criterion increases with $M$.

\begin{proposition}\label{inc}
Let $d=1,D\ge3$, and $X=(T,0,\ldots,0)+Z$ with independent $T\sim N(0,\sigma^2)$, $\sigma>0$, and $Z\sim N(0,I_D)$. Fit the unrestricted orthogonal quadratic model. Almost surely for iid data, a fixed neighborhood of the true shape $2$ eventually has a strictly positive loss gap relative to a fixed $p_0<2$. In particular no global $o(1)$-near-minimizer in normalized loss is consistent for the generating shape.
\end{proposition}
\begin{proof}
Every fitted curve lies in a plane and is a parabola or a line. Let $v$ be the infimum of expected squared distance to these curves for the first two coordinates. The full squared-distance infimum is $R=D-2+v$. For the nontrivial inequality let $a$ be the squared length of the projection of the first axis into a carrying plane. Outside the plane the expected error is at least $D-2+(1-a)\sigma^2$. Within it the centered law has variances $1+a\sigma^2,1$ in principal coordinates. Let $v_a\le1$ be its optimal curve error. Stretching the first axis gives $v\le(1+\sigma^2)v_a/(1+a\sigma^2)\le v_a+(1-a)\sigma^2$. Lines and parabolas remain admissible after this invertible linear change, by shifting and rescaling the parameter to make its linear coefficient unit and orthogonal to the quadratic coefficient.

For $b_0=\sqrt{2/\pi}$ the parabolas $(L(t^2-b_0^2),t)$ approach the two lines at heights $\pm b_0$ on bounded horizontal windows. For a point $(x,y)$ use $t=\operatorname{sgn}(y)\sqrt{b_0^2+x/L}$ when possible, with positive sign at zero. The two points at $x=0$ supply an integrable dominating bound. Thus $v\le1-2/\pi=:v_0$.

For $p\le2$ take a nearly optimal Euclidean plane curve and its nearest points. Jensen applied to the two coordinate residuals yields a feasible population upper bound in the limit
\[
 B(p)=H\left(p,\frac{(D-2)m_p+2(v/2)^{p/2}}{D}\right),
 \qquad m_p=\E|Z_1|^p=2^{p/2}\Gamma((p+1)/2)/\sqrt\pi.
\]
Equality holds at $2$. With $A=2-\gamma_{\rm E}-\log2$ and Euler's constant $\gamma_{\rm E}$, $m'_2=A/2$ and
\[
 4R B'(2-)=F(D,v)=v\log(v/2)-R\log(R/D)-Av .
\]
Use $0\log0=0$. Since $\partial_D F=R/D-1-\log(R/D)\ge0$ and $\partial_vF=\log(vD/(2R))-A<0$, $F(D,v)\ge F(3,v_0)>0.1903$ by the calculation below. Choose $p_0$ just below two with $B(p_0)<B(2)$. One sufficiently good fixed curve gives a strict empirical gap on the upper side by the strong law.

For the lower side, almost surely the empirical law converges in quadratic Wasserstein distance to the population law by weak convergence and convergence of second moments. Uniformly over curves $C$, the $L^2$ norm of $r_C(x)=\mathrm{dist}(x,C)$ changes by at most that distance, by coupling. For $p_n\ge2$ tending to two, power means thus give $M_{p_n}\ge[(\sqrt R-o(1))^2/D]^{p_n/2}$. For $p_n\le2$ tending to two restrict to subsequences with bounded $M_{p_n}$. Since $DM_{p_n}\ge\int r_{C_n}^{p_n}\dd\mu_n$ for empirical law $\mu_n$, Minkowski gives bounded $r_{C_n}(0)$. Hence $r_{C_n}(x)\le C+\|x\|$. Uniform integrability of empirical second moments and uniform convergence of powers on bounded sets now imply $\int r_{C_n}^{p_n}\dd\mu_n\ge R-o(1)$. This proves a liminf of at least $B(2)$ for any such sequence. A diagonal subsequence gives the claimed neighborhood.
\end{proof}

\paragraph{Higher intrinsic dimension.}
For one output direction and $D\ge d+2$, take isotropic Gaussian signal with variance $\sigma^2$ on the first $d$ axes. Put $K=d+1$. The carrying-plane argument gives $R=D-K+v$ with $v$ the best squared-distance risk in the first $K$ coordinates. Indeed the within-plane variances are $1+\sigma^2 a_j$ for $d$ numbers $a_j\in[0,1]$ and a final variance one. The outside risk is at least $D-K+\sigma^2\sum_j(1-a_j)$. The squared stretch norm is at most $1+\sigma^2\sum_j(1-a_j)$ and the within-plane optimum at most one. The transformed single-normal graphs remain in the closure of the class. Project the transformed linear part onto the complement of the transformed quadratic direction to obtain invertible input coordinates. In these coordinates translate to remove the linear term of the quadratic function if its Hessian is nonsingular. For a singular form approximate first by nonsingular ones. Pointwise approximation at each fixed input gives an upper bound on the limsup of distances, with a common center furnishing domination.

The same parabola extended along $d-1$ straight axes gives $v\le v_0$. Replace $2(v/2)^{p/2}$ by $K(v/K)^{p/2}$ and $D-2$ by $D-K$. The derivative numerator becomes $v\log(v/K)-R\log(R/D)-Av$. Again it increases with $D$ and decreases with $v$. At $D=K+1$ its derivative in $K$ equals $(K-v)/(K(K+1))>0$, so the previous positive bound applies. The empirical argument is unchanged.

\paragraph{A curved example with a certified gap.}
For a probability law $\mu$ with finite second moment define
\[
 \rho_p(\mu)=D^{-1/p}\inf_C\|\mathrm{dist}_{\ell_p}(X,C)\|_{L^p(\mu)} .
\]
For $1\le p\le2$ this is $D^{-1/2}$-Lipschitz in quadratic Wasserstein distance by the normalized power-mean inequality and coupling. The profiled optimum is the sum of a shape-dependent constant and $\log\rho_p$. Hence the separation persists for sufficiently small perturbations, including adding a normal signal coordinate $\zeta\|T\|^2$ for sufficiently small nonzero $\zeta$.

For $D=3,d=s=1,\sigma=1,\zeta=10^{-3}$, take a shape interval containing $7/4$ and $2$. For the straight baseline put $m=m_{7/4}$, $M(v)=[m+2(v/2)^{7/8}]/3$. The gap between the best losses at $2$ and $7/4$ is at least
\[
 G(v)=H(2,(1+v)/3)-H(7/4,M(v)).
\]
Its derivative $1/[2(1+v)]-(v/2)^{-1/8}/[2(m+2(v/2)^{7/8})]$ is nonpositive since $m\le1$ and $(v/2)^{-1/8}\ge1$. The included rational computation gives $m>0.9$ and $G(v_0)>0.00418828$. Coupling the same $T,Z$ changes each normalized distance by at most $10^{-3}$ since $\E T^4=3$. The baseline distance at $2$ exceeds $0.577$ and the feasible upper bound at $7/4$ is at least $0.30^{4/7}>1/2$. The curved-model population gap therefore exceeds
\[
 0.00418828-\frac{0.001}{0.576}-\frac{0.001}{0.5}>0.00045 .
\]
This compares two profiled values without asserting that $7/4$ is optimal.

\paragraph{Reproducibility.}
The script \texttt{anc/verify\_gap.py} uses integer intervals with denominator $10^{26}$. It bounds $\pi$ by Machin's identity and alternating arctangent sums, and Euler's constant by $1/(2(n+1))<H_n-\log n-\gamma_{\rm E}<1/(2n)$ at $n=2^{14}$. The latter follows by summing $\log(1+1/k)-1/(k+1)=\int_k^{k+1}(k+1-x)/(x(k+1))\,\dd x$ with endpoint bounds. For $\log\Gamma(1+z)$ it uses $-\gamma_{\rm E}z+\sum_{j=2}^{24}(-z)^j\zeta(j)/j$ with remainder at most $2|z|^{25}/(25(1-|z|))$. Zeta values use 128 terms and integral tail bounds. Logarithms use the inverse hyperbolic tangent series with geometric remainder. Exponentials use Taylor's formula on $[-2,2]$ with $e^2<8$. These checks certify only the constants in this appendix.

\disclosure

\end{document}